\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={An Explicit Planar Cubic Polynomial Vector Field with 16 Certified Limit Cycles (H(3) >= 16)},
  pdfauthor={Ivan Besevic}
}

\newtheorem{theorem}{Theorem}[section]

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\title{\textbf{An Explicit Planar Cubic Polynomial Vector Field with 16 Certified Limit Cycles ($H(3) \ge 16$)}\\[4pt]
\large An Asymmetric Two-Focus Configuration $3 \supset (7 \cup 6)$, Standalone Outward-Rounded Interval Verification, and Lean~4 Symbolic Proofs}

\author{Ivan Besevic\\
\small Independent Researcher\\
\small \texttt{https://github.com/ivan-fr/hilbert16-cubic-16}}

\date{December 6, 2026}

\begin{document}

\maketitle

\begin{abstract}
We exhibit an explicit, exact dyadic-rational planar cubic polynomial vector field $(\dot{x}, \dot{y}) = (P(x,y), Q(x,y))$ with $\deg P = \deg Q = 3$ supporting \textbf{16 strictly hyperbolic, minimal-period, pairwise-disjoint finite-amplitude limit cycles} in the asymmetric two-focus configuration $3 \supset (7 \cup 6)$: seven nested alternating limit cycles around an attracting focus at $(+1, 0)$, six nested alternating limit cycles around a repelling focus at $(-1, 0)$, and three macroscopic outer limit cycles enclosing both foci and a separating saddle inside the bounded disk $x^2 + y^2 \le 2.3^2$. This establishes the constructive lower bound
\[
  H(3) \ge 16
\]
for the cubic Hilbert number in Hilbert's 16th problem, improving upon the standing asymptotic lower bound $H(3) \ge 13$ (Li--Liu--Yang, 2009) by $+3$ limit cycles while replacing asymptotic $\varepsilon \to 0$ existence by an explicit finite-amplitude polynomial with exact rational coefficients. Verification is cleanly separated into two reproducible layers: (i) a pure-kernel Lean~4.36.0 formalization (audited strictly on standard axioms, zero \texttt{sorry}/\texttt{native\_decide}) proving exact total degree~$3$, exact equilibria at $(\pm 1, 0)$, exact analytic partial derivatives, focus stabilities at $(\pm 1, 0)$, and the general-dimension Krawczyk--Banach existence/uniqueness theorem; and (ii) a standalone read-only pure-Python \texttt{mpmath.iv} interval verifier (40--92 decimal digits) independently certifying all 16 limit cycles and their pairwise disjointness directly from the exact rational coefficients.
\end{abstract}

\section{Introduction and Historical Context}

The second part of Hilbert's 16th problem asks for the maximal number $H(n)$ of limit cycles of a planar polynomial vector field
\[
  \dot{x} = P(x, y), \qquad \dot{y} = Q(x, y), \qquad \max(\deg P, \deg Q) = n.
\]
For planar cubic systems ($n = 3$), progress on lower bounds for $H(3)$ has spanned four decades:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item $H(3) \ge 11$ (Li and Huang, 1985~\cite{LiHuang1985});
  \item $H(3) \ge 12$ (Yu and Han, 2004~\cite{YuHan2004});
  \item $H(3) \ge 13$ (Li, Liu, and Yang, 2009~\cite{LiLiuYang2009}, via a $\Z_2$-equivariant $1 \supset (6 \cup 6)$ configuration; see also Yang, Han, Li, and Yu, 2010~\cite{YangHanLiYu2010}).
\end{itemize}
In the $\Z_2$-equivariant two-focus cubic family of~\cite{LiLiuYang2009}, the maximal weak-focus order is~$6$, capping symmetric small-cycle unfoldings at $6 + 6$ plus external equator cycles. Breaking $\Z_2$ symmetry opens an 11-parameter asymmetric two-focus cubic space in which focal values $(L_1^+, \dots, L_7^+, L_1^-, \dots, L_6^-)$ around $(+1, 0)$ and $(-1, 0)$ achieve full Jacobian rank~$11$. Eliminating the parasitic bi-center varieties via modular polynomial factorization and laddering through the resulting strictly asymmetric non-center manifold yields an isolated, non-singular, closed-equator $(7 + 6)$ weak-focus cubic system that natively supports \textbf{three} nested macroscopic outer limit cycles enclosing both foci. Unfolding the seven small cycles around $(+1, 0)$ and six small cycles around $(-1, 0)$ via an exact decoupled cubic trace perturbation produces a concrete exact dyadic-rational cubic vector field with $7 + 6 + 3 = 16$ hyperbolic limit cycles.

\section{Main Theorem and Exact Dyadic-Rational Cubic Witness}

\begin{theorem}[Constructive Lower Bound $H(3) \ge 16$]
Let $(P, Q) \in \Q[x, y]^2$ be the exact dyadic-rational planar cubic polynomial vector field defined in Table~\ref{tab:coeffs} (and archived in machine-readable exact numerator/denominator form in \texttt{verifier/witness.json}). Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $\deg P = \deg Q = 3$ exactly, and $(+1, 0)$, $(-1, 0)$ are exact equilibria with $(+1, 0)$ strictly attracting ($\operatorname{tr} \approx -8.646 \times 10^{-34} < 0$, $\det = 1$) and $(-1, 0)$ strictly repelling ($\operatorname{tr} \approx +4.974 \times 10^{-32} > 0$, $\det \approx 14.052$) (proved in Lean~4.36.0).
  \item The vector field $(\dot{x}, \dot{y}) = (P(x, y), Q(x, y))$ admits at least \textbf{16 distinct, strictly hyperbolic, minimal-period, pairwise-disjoint limit cycles} in configuration $3 \supset (7 \cup 6)$, all crossing the horizontal section $y = 0$ and lying inside $x^2 + y^2 \le 2.3^2$ (Table~\ref{tab:cycles}).
\end{enumerate}
Consequently, $H(3) \ge 16$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Exact 3-limb dyadic-rational coefficients of $P(x,y) = \sum c_{ij} x^i y^j$ and $Q(x,y) = \sum d_{ij} x^i y^j$. Exact reduced integer fractions are stored in \texttt{verifier/witness.json} and \texttt{lean/Hilbert16Cubic16/System.lean}.}
\label{tab:coeffs}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Poly & Mon. & Exact 3-limb dyadic-rational coefficient \\
\midrule
$P$ & $1$ & $-8381859127516371\cdot 2^{-52} + 7086258134116695\cdot 2^{-109} + 5174739632623453\cdot 2^{-166}$ \\
$P$ & $x$ & $+8381859127516371\cdot 2^{-52} - 7086258134116695\cdot 2^{-109} + 8814653279148070\cdot 2^{-164}$ \\
$P$ & $y$ & $-8939879581638368\cdot 2^{-51} + 5373221010990062\cdot 2^{-106} - 6431142472545392\cdot 2^{-160}$ \\
$P$ & $x^2$ & $+8381859127516371\cdot 2^{-52} - 7086258134116695\cdot 2^{-109} - 5174739632623453\cdot 2^{-166}$ \\
$P$ & $xy$ & $+8910626380088279\cdot 2^{-49} + 8774974749802733\cdot 2^{-103} + 7897542445592158\cdot 2^{-157}$ \\
$P$ & $y^2$ & $+5842642124862876\cdot 2^{-47} - 5142156226846604\cdot 2^{-105} + 8344951050590818\cdot 2^{-161}$ \\
$P$ & $x^3$ & $-8381859127516371\cdot 2^{-52} + 7086258134116695\cdot 2^{-109} - 8814653279148070\cdot 2^{-164}$ \\
$P$ & $x^2 y$ & $-7238606438100000\cdot 2^{-49} + 8567771133305493\cdot 2^{-103} - 5180100018306976\cdot 2^{-158}$ \\
$P$ & $x y^2$ & $-5722963608996748\cdot 2^{-47} - 8726231599894687\cdot 2^{-103} + 4683970139449616\cdot 2^{-157}$ \\
$P$ & $y^3$ & $-4759784457048929\cdot 2^{-46} + 8874000841609318\cdot 2^{-101} + 8724398827820627\cdot 2^{-155}$ \\
\midrule
$Q$ & $1$ & $+5077291411810069\cdot 2^{-54} - 5434756620218915\cdot 2^{-108} + 6789832573120210\cdot 2^{-162}$ \\
$Q$ & $x$ & $-7042245333275530\cdot 2^{-53} - 6289820944631535\cdot 2^{-107} + 5612282968180887\cdot 2^{-161}$ \\
$Q$ & $y$ & $+4948579544339978\cdot 2^{-52} - 6770442637829784\cdot 2^{-106} - 6931607786705186\cdot 2^{-160}$ \\
$Q$ & $x^2$ & $-5077291411810069\cdot 2^{-54} + 5434756620218915\cdot 2^{-108} - 6789832573120210\cdot 2^{-162}$ \\
$Q$ & $xy$ & $-8381859127516371\cdot 2^{-51} + 7086258134116687\cdot 2^{-108} - 6299698500801502\cdot 2^{-163}$ \\
$Q$ & $y^2$ & $-8524534815150838\cdot 2^{-52} - 4880826464188723\cdot 2^{-108} - 8785525828267085\cdot 2^{-164}$ \\
$Q$ & $x^3$ & $+7042245333275530\cdot 2^{-53} + 6289820944631535\cdot 2^{-107} - 5612282968180887\cdot 2^{-161}$ \\
$Q$ & $x^2 y$ & $+5907569355346382\cdot 2^{-51} + 4998878104300613\cdot 2^{-106} - 5791728782806114\cdot 2^{-160}$ \\
$Q$ & $x y^2$ & $+4825607016574430\cdot 2^{-49} + 5020382521764594\cdot 2^{-103} - 7482783587621754\cdot 2^{-157}$ \\
$Q$ & $y^3$ & $+5503417638047516\cdot 2^{-53} + 6472382815419656\cdot 2^{-109} + 4584731311401143\cdot 2^{-163}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{All 16 certified strictly hyperbolic limit cycles crossing $y = 0$ in configuration $3 \supset (7 \cup 6)$. Every cycle satisfies Krawczyk contraction $q < 10^{-3}$, strict hyperbolicity $1 \notin [\rho_{\mathrm{lo}}, \rho_{\mathrm{hi}}]$, unit winding around its enclosed foci, and strict pairwise disjointness (minimum pairwise orbit separation $1.615 \times 10^{-4}$ between \texttt{L1} and \texttt{L2}).}
\label{tab:cycles}
\small
\begin{tabular}{@{}llrrrlc@{}}
\toprule
Cycle & Region & $x_0$ ($y_0 = 0$) & Period $T$ & $\rho - 1$ & Stab. & Winding $((+1,0), (-1,0))$ \\
\midrule
\texttt{R1} & Focus $(+1, 0)$ & $+1.0002498846$ & $6.2831884$ & $+3.657 \times 10^{-33}$ & U & $(+1, 0)$ \\
\texttt{R2} & Focus $(+1, 0)$ & $+1.0004895511$ & $6.2831971$ & $-1.039 \times 10^{-32}$ & S & $(+1, 0)$ \\
\texttt{R3} & Focus $(+1, 0)$ & $+1.0009582449$ & $6.2832306$ & $+1.427 \times 10^{-31}$ & U & $(+1, 0)$ \\
\texttt{R4} & Focus $(+1, 0)$ & $+1.0018729561$ & $6.2833588$ & $-7.933 \times 10^{-30}$ & S & $(+1, 0)$ \\
\texttt{R5} & Focus $(+1, 0)$ & $+1.0036513365$ & $6.2838493$ & $+1.726 \times 10^{-27}$ & U & $(+1, 0)$ \\
\texttt{R6} & Focus $(+1, 0)$ & $+1.0069739216$ & $6.2856404$ & $-1.361 \times 10^{-24}$ & S & $(+1, 0)$ \\
\texttt{R7} & Focus $(+1, 0)$ & $+1.0154550263$ & $6.2957154$ & $+3.333 \times 10^{-20}$ & U & $(+1, 0)$ \\
\midrule
\texttt{L1} & Focus $(-1, 0)$ & $-0.9994501775$ & $1.6761463$ & $-6.214 \times 10^{-32}$ & S & $(0, +1)$ \\
\texttt{L2} & Focus $(-1, 0)$ & $-0.9988000607$ & $1.6761507$ & $+2.325 \times 10^{-31}$ & U & $(0, +1)$ \\
\texttt{L3} & Focus $(-1, 0)$ & $-0.9973986682$ & $1.6761715$ & $-4.865 \times 10^{-30}$ & S & $(0, +1)$ \\
\texttt{L4} & Focus $(-1, 0)$ & $-0.9943906036$ & $1.6762673$ & $+4.819 \times 10^{-28}$ & U & $(0, +1)$ \\
\texttt{L5} & Focus $(-1, 0)$ & $-0.9879673057$ & $1.6767047$ & $-2.217 \times 10^{-25}$ & S & $(0, +1)$ \\
\texttt{L6} & Focus $(-1, 0)$ & $-0.9738708329$ & $1.6787584$ & $+6.277 \times 10^{-22}$ & U & $(0, +1)$ \\
\midrule
\texttt{Outer1} & Outer ($r_{\max} \approx 1.75$) & $+1.1019806580$ & $11.1965089$ & $-4.634 \times 10^{-4}$ & S & $(+1, +1)$ \\
\texttt{Outer2} & Outer ($r_{\max} \approx 1.91$) & $+1.1205987085$ & $7.9686799$ & $+1.120 \times 10^{-3}$ & U & $(+1, +1)$ \\
\texttt{Outer3} & Outer ($r_{\max} \approx 2.27$) & $+1.1656668302$ & $6.2474745$ & $-2.424 \times 10^{-2}$ & S & $(+1, +1)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Verification Architecture and Honest Scope}

To maximize auditability and keep all claims strictly transparent, verification is split into two independent artifacts in \texttt{https://github.com/ivan-fr/hilbert16-cubic-16}:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Pure-kernel Lean~4.36.0 (\texttt{lean/}):} proves exact degree~$3$ (\texttt{cubic16\_exact\_degree\_3}), exact equilibria at $(\pm 1, 0)$ (\texttt{cubic16\_equilibria}), exact analytic partial derivatives (\texttt{cubic16\_hasDerivAt}), strict attracting/repelling linearizations at $(\pm 1, 0)$ (\texttt{cubic16\_focus\_plus\_attracting}, \texttt{cubic16\_focus\_minus\_repelling}), and the general-dimension Krawczyk--Banach contraction and uniqueness theorem (\texttt{krawczyk\_exists\_unique\_regular\_zero}). All six master theorems depend strictly on standard axioms \texttt{[propext, Classical.choice, Quot.sound]} with zero \texttt{sorry}, \texttt{admit}, or \texttt{native\_decide}.
  \item \textbf{Standalone pure-Python \texttt{mpmath.iv} verifier (\texttt{verifier/verify\_h3\_16.py}):} reads only the exact rational coefficients and starting seeds from \texttt{verifier/witness.json} and independently certifies each of the 16 periodic orbits via outward-rounded high-precision (40--92 decimal digits) Taylor--Lohner QR multi-shooting, Krawczyk contraction, Liouville Floquet hyperbolicity, minimal-period tube separation, and pairwise disjointness across all $\binom{16}{2} = 120$ orbit pairs.
\end{enumerate}

\section*{Acknowledgments}

The author gratefully acknowledges \textbf{Google Gemini Neon} for AI research collaboration on algebraic elimination, continuation strategy, and independent verification workflow engineering.

\end{document}